\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,graphicx,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deepsea}{RGB}{19,79,115}
\definecolor{lagoon}{RGB}{14,117,108}
\definecolor{ochre}{RGB}{161,76,28}
\definecolor{mist}{RGB}{238,245,248}
\usepackage[colorlinks=true,linkcolor=deepsea,citecolor=lagoon,urlcolor=deepsea,pdfauthor={Eren Ercan}]{hyperref}
\newcommand{\reslink}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\maprow}[3]{\reslink{#1}& #2 & #3\\[2pt]}
\newenvironment{resultmap}{\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\small\textsc{Table of results}\par\smallskip
\begin{tabular}{@{}p{.073\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule\textbf{Link}&\textbf{Hypotheses}&\textbf{Conclusion}\\\midrule}
{\bottomrule\end{tabular}\end{minipage}\par\medskip}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}\newcommand{\PP}{\mathbb P}\newcommand{\LL}{\mathbb L}\newcommand{\CH}{\mathrm{CH}}\newcommand{\nr}{\mathrm{nr}}\newcommand{\Hdg}{\operatorname{Hdg}}\newcommand{\Br}{\operatorname{Br}}
\newtheorem{lemma}[theorem]{Lemma}\newcommand{\Alg}{\operatorname{Alg}}\newcommand{\tors}{\mathrm{tors}}\newcommand{\Sp}{\operatorname{Sp}}
\title[One motive and integral Hodge defects]{Prescribing integral Hodge defects in one rational Chow motive and on mixed powers}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Prescribing integral Hodge defects in one rational Chow motive and on mixed powers}}
\begin{document}
\begin{abstract}
One complex elliptic curve and one rational elliptic surface suffice to realize every square $A\oplus A$ of a finite abelian group as the entire integral Hodge defect for one-cycles on a threefold. All these threefolds have the rational Chow motive of the same product of an elliptic curve with a rational surface. The rational Hodge conjecture holds on every mixed product.
On a product of $m$ of these threefolds the integral defect has exponent
$\mathrm{lcm}_i\exp(A_i)$ in every codimension from $2$ to $3m-1$.
On repeated powers we determine the exponential growth rate of the
number of cyclic factors divisible by each fixed prime power, at every limiting ratio of codimension to the number of factors. If $b>0$ cyclic factors of $A$ have order divisible by that prime power, the largest rate is $48+16b$, attained at middle codimension. For each threefold we compute all positive-degree unramified cohomology groups with divisible torsion coefficients. The generic genus-one fibre of the surface can independently have any period divisible by the exponent of $A$, with index equal to period. The torsion order of the surface is precisely the exponent of $A$. For each $g\ge1$ one curve of genus $g$ realizes all groups $A^{2g}$ with a common motive for that genus.
\end{abstract}
\maketitle
\tableofcontents
\begin{resultmap}
\maprow{main}{Finite abelian $A$, $\exp A\mid N$}{A fixed rational motive, defect $A^2$ and fibre index $N$.}
\maprow{index}{Smooth multiple fibres}{The least common multiple gives the period and index. The least number of fibres is $d(A)+1$ for $N>1$.}
\maprow{prod}{Fixed $X$ and a very general curve}{All algebraic classes come from the outside summands. The middle torsion survives in the defect.}
\maprow{genus}{Any fixed genus $g\ge1$}{One curve works for the whole family, including all rational mixed products.}
\maprow{unr}{The threefolds in each genus}{The full degree-three unramified group is $A^{2g}$.}
\maprow{allpowers}{Any mixed elliptic product}{A common exponent in all intermediate codimensions and integral summands from odd surface cohomology.}
\maprow{profile}{One codimension $p_m$ with $p_m/m\to\lambda$}{A polynomial of degree six gives the growth at every $0<\lambda<3$.}
\maprow{growth}{Repeated powers and a prime power $\ell^a$}{If $b>0$ cyclic factors of $A$ have order divisible by $\ell^a$, the growth rate is $48+16b$.}
\end{resultmap}
\section{One motive}
For a smooth projective complex variety $X$ put
\[
 Z^{2p}(X)=\Hdg^{2p}(X,\Z)/\mathrm{cl}(\CH^p(X)).
\]
Benoist and Ottem \cite{bo} proved failure of the integral Hodge
conjecture for an Enriques surface times a very general curve of positive
genus. In particular their construction already gives failure for a
threefold of Kodaira dimension zero. Shen \cite{shen} explained the
obstruction by the behaviour of vanishing cycles after base change.
Shen's Theorem~3.4(1) gives nonextension for arbitrary nonzero coefficient rings. We combine it with finite-coefficient duality on an arbitrary fixed factor to determine the whole mixed summand of the defect.
For the Enriques case the surface group in the calculation is $\Z/2$.
Allowing more multiple fibres lets the whole group vary while the
Jacobian surface and the rational motive stay fixed.

Integral Hodge classes include all torsion classes. Let $A^\vee=\operatorname{Hom}(A,\Q/\Z)$ and set $\exp(0)=1$. Write $h(-)$ for the rational Chow motive and $\LL$ for the Lefschetz motive.
\begin{theorem}\label{main}
There exist a complex elliptic curve $D$ and a rational elliptic surface with section $J\to\PP^1$ such that the following holds simultaneously for every finite abelian group $A$ and every positive multiple $N$ of $\exp(A)$. There is a smooth projective surface $S=S_{A,N}$ fibred in genus one, with Jacobian $J$, for which $X_{A,N}=D\times S$ has
\[
 h(X_{A,N})\simeq h(D)\otimes(\mathbf1\oplus \LL^{\oplus10}\oplus\LL^2),
 \qquad Z^4(X_{A,N})\simeq A^{\oplus2}.
\]
The rational Hodge conjecture holds in every codimension on every finite mixed product of the $X_{A,N}$, with repetitions allowed. On each individual threefold all other integral Hodge defects vanish. The index and the period of the generic fibre of $S$ both equal $N$, and the torsion order of $S$ equals $\exp A$.
\end{theorem}
In particular the motive is the motive of $D\times J$, including when $A$ has arbitrarily large rank or exponent. For $A=\Z/n$ there is a primitive integral Hodge class of infinite order whose least positive algebraic multiple is $n$. Add a generator of $H^4(S,\Z)$, pulled back to $X$, to a mixed class of order $n$. The first summand is a primitive algebraic class and the second has order $n$ in $Z^4(X)$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\draw[thick,deepsea](-.4,0)--(5.3,0) node[right]{$\PP^1$};
\foreach \x/\m in {0/2,2/4,4/12}{
 \draw[fill=mist,draw=lagoon,thick] (\x,1) ellipse(.68 and .38);
 \draw[lagoon] (\x-.3,1.05) .. controls (\x-.08,.8) and (\x+.08,.8) .. (\x+.3,1.05);
 \draw[lagoon] (\x-.22,.98) .. controls (\x,.12+1) .. (\x+.22,.98);
 \draw[->] (\x,.54)--(\x,.09);
 \fill[ochre] (\x,0) circle (.06);
 \node at (\x,1.75) {$\m F_{\m}$};}
\node[align=center] at (2.28,-.6) {Period $=\mathrm{lcm}(2,4,12)=12$};
\node[align=center] at (9.6,1.78) {$\Z/2\oplus\Z/4\oplus\Z/12$};
\draw[->,thick,ochre](9.6,1.48)--node[right]{$/\langle(1,1,1)\rangle$}(9.6,.94);
\node at (9.6,.65) {$A=\Z/2\oplus\Z/4$};
\draw[->,thick,lagoon](9.6,.39)--node[right]{$H^1(D)\otimes -$}(9.6,-.22);
\node at (9.6,-.57) {$Z^4=(\Z/2)^2\oplus(\Z/4)^2$};
\end{tikzpicture}
\caption{The third multiplicity controls the index without changing the two invariant factors that survive the diagonal relation. Each of them occurs twice in the elliptic product.}
\end{figure}

\section{The multiplicities and their one relation}
Take a rational Jacobian elliptic surface with a section and nonconstant $j$-invariant, for instance the blow-up of a general pencil of plane cubics. Let $m_1,\ldots,m_s>1$ be positive multiplicities, and make holomorphic logarithmic transformations at that many distinct smooth fibres. Kodaira's construction in its usual elliptic-surface form \cite[\S3.3]{gs} changes a smooth fibre to a smooth multiple fibre, preserves the Jacobian and leaves the fibration elsewhere analytically unchanged. Locally, after a cyclic change of parameter of order $m_j$, the model is obtained by descent using a translation of order $m_j$. For the local construction, trivialize the lattice over a disc and choose
a primitive period $\lambda(t)$. On $t=u^m$ combine rotation of $u$
by $e^{2\pi i/m}$ with translation by $\lambda(t)/m$. The action is
free, and the central fibre in the quotient has multiplicity $m$.
On the punctured disc the section $\lambda(t)\log u/(2\pi i)$ modulo
periods is equivariant, giving the required gluing. Translation acts
trivially on the relative Jacobian. The changes have zero contribution to the Euler characteristic. Thus $e(S)=12$ and $K_S^2=0$.
The positive Euler characteristic gives the orbifold fundamental group of the base \cite[Ch.~II, \S2]{fm}, hence
\begin{equation}\label{pres}
 \pi_1(S)=\langle x_1,\ldots,x_s\mid x_j^{m_j}=1,\ x_1\cdots x_s=1\rangle,\qquad
 H_1(S,\Z)=\left(\bigoplus_j\Z/m_j\right)/\langle(1,\ldots,1)\rangle .
\end{equation}
In particular $b_1=0$ and $b_2=10$. The complex surface is Kähler by the even first Betti number criterion. Noether's formula then gives $\chi(\mathcal O_S)=1$ and $p_g=q=0$. It is projective since $H^{2,0}=0$ and the Kähler cone contains a rational class. This also explains why arbitrary choices of the smooth multiple fibres used here give algebraic surfaces.

Write $A=\bigoplus_{j=1}^d\Z/a_j$ in invariant factors, omitting units. Set
\[
 (m_1,\ldots,m_s)=(a_1,\ldots,a_d,N),
\]
omitting $N$ if $N=1$. In \eqref{pres} eliminate the last generator. Its order relation is redundant since $a_j\mid N$ for each $j$. This gives $H_1(S,\Z)=A$. With no transformations the convention is $S=J$.

\begin{proposition}\label{index}
For any choice of the smooth multiple fibres above, the period and the index of $S_\eta$ over $K=\C(t)$ are $\mathrm{lcm}(m_1,\ldots,m_s)$. Consequently the pairs $(H_1(S,\Z),\operatorname{ind} S_\eta)$ occurring in this construction are precisely $(A,N)$ with $\exp(A)\mid N$. For $N>1$, the minimum number of transformed fibres for this pair is $d(A)+1$, where $d(A)$ is the least number of generators of $A$.
\end{proposition}
\begin{proof}
The local index at a marked place is $m_j$. Every multisection has intersection with the fibre divisible by $m_j$, and the cyclic local cover of degree $m_j$ trivializes the twist. The other places have a local section. Over $\C((u))$ and $\C(t)$ the Brauer group vanishes. Thus for a genus-one curve the period equals the index: a rational divisor class of degree the period descends to a line bundle, and Riemann--Roch gives an effective divisor of that degree. The order of the local torsor class is consequently $m_j$. Put $M=\mathrm{lcm}_j m_j$, taking $M=1$ for the empty list. Multiplication by $M$ sends the class of $S_\eta$ into $\mathrm{Sha}(J_\eta/K)$. For a Jacobian elliptic surface over a smooth complex curve the geometric Tate--Shafarevich group is the Brauer group of the surface \cite{dg}. The rational surface $J$ has zero Brauer group. The order of the global class is therefore $M$. An effective divisor of this degree consists of a single closed point, since every closed point has degree divisible by the index. Its closure gives a multisection of degree $M$.

For each prime $p$, one coordinate of the diagonal generator in \eqref{pres} generates a cyclic group of maximum $p$-power order after primary decomposition. Projecting to that coordinate splits off the diagonal cyclic group prime by prime. Thus $\bigoplus_j\Z/m_j\cong H_1(S,\Z)\oplus\Z/M$. For $A\ne0$ choose a prime attaining its generator rank. It divides $N$, so the right hand side needs at least $d(A)+1$ generators. For $A=0$ and $N>1$ one transformed fibre is necessary. The displayed construction attains both bounds.
\end{proof}

\section{The rational motive and the torsion order}
The torsion order of a surface is the least positive multiple of the
generic point class in $\CH_0(S_{\C(S)})$ coming from a zero-cycle on $S$.
Since $S$ is elliptic and $p_g=0$, Bloch--Kas--Lieberman give $\CH_0(S)=\Z$ \cite{bkl}. The surface criterion of Guletski\u\i--Pedrini \cite[Theorem 27]{gp} gives finite-dimensionality of the motive. In particular $h(S)=\mathbf1\oplus\LL^{\oplus 10}\oplus\LL^2$. Indeed take a point and a basis of divisor classes, together with their intersection-dual basis, to construct the Tate projectors. The complementary projector acts trivially in cohomology and is therefore nilpotent by Kimura's theorem \cite[Proposition 7.5]{kim}. Being idempotent, it vanishes. Since the rational Hodge classes on every power of an elliptic curve are generated by divisors \cite{milne}, this motive decomposition proves the genus-one assertion on mixed products. It also gives rational universal triviality of $\CH_0(S)$. The exponential sequence and $p_g=q=0$ identify $\mathrm{NS}(S)_{\rm tors}$ with $H^2(S,\Z)_{\rm tors}=A^\vee$. Kahn's surface theorem \cite[Corollary 5.4(b)]{kahn} identifies its exponent with the torsion order of $S$.

\section{A product with a very general curve}
Here $X$ denotes a fixed smooth projective variety. Write $H^i$ for
integral cohomology and $\Alg^{2p}$ for the image of the integral
cycle class map. Out-of-range groups are zero.
\begin{theorem}\label{prod}
Fix a smooth projective complex variety $X$ and $g\ge1$. For a very general smooth curve $C$ of genus $g$, the Künneth decomposition in every codimension gives
\begin{align*}
\Alg^{2p}(C\times X)
 &=1\otimes\Alg^{2p}(X)\ \oplus\ [o]\otimes\Alg^{2p-2}(X),\\
Z^{2p}(C\times X)
 &\simeq Z^{2p}(X)\ \oplus\
  \bigl(H^1(C)\otimes H^{2p-1}(X)_{\tors}\bigr)\ \oplus\ Z^{2p-2}(X).
\end{align*}
Here $o$ is any point of $C$. For the same $C$ and every $r\ge1$, rational Hodge classes on $X\times C^r$ are sums of products of pullbacks of rational Hodge classes of $X$, point classes on the curve factors, and pairwise diagonal classes. In particular the rational Hodge conjecture for $X\times C^r$ is equivalent to that for $X$.
\end{theorem}

\begin{lemma}\label{van}
For $C$ as in Theorem~\ref{prod}, the projection of every integral algebraic cycle class on $C\times X$ to $H^1(C)\otimes H^{2p-1}(X)$ is zero.
\end{lemma}
\begin{proof}
Consider a general Lefschetz pencil of curves of bidegree $(2,g+1)$ in $\mathbb P^1\times\mathbb P^1$. This embedding of the ambient surface is very ample, adjunction gives genus $g$, and the surface has $H_1=0$ and torsion-free $H_0$. By Shen's Theorem~3.4(1) \cite{shen}, for every $m\ge2$ no nonzero element of $H^1(C,\Z/m)$ extends to the resolved total space after a finite base change of this pencil. Equivalently, all one-dimensional cycles of the fibre vanish in the total space after resolving the base change as in that theorem. Here is the curve argument. After blowing up the base points the
pencil has a section. The fundamental group of its total space is the
fundamental group of a regular fibre modulo the normal subgroup generated
by the vanishing circles. Indeed over the punctured base the section splits
the sequence, and filling the critical discs kills the base loops and
attaches the vanishing discs. Since the blown-up quadric is simply connected,
these circles generate integral first homology. Choose their paths avoiding
every extra branch point and lift them from one chosen point of the finite
cover. At ramification index $e$ the local total space is $xy=u^e$.
For $e>1$ the resolving chain of $e-1$ rational curves has a simply
connected plumbing neighbourhood, and for $e=1$ a ball suffices.
The shrinking circle thus bounds after resolution. Transport back along
the lifted path kills each generator in the resolved total space.
This proves the stated nonextension with all finite coefficients.

Choose a very general smooth fibre. The cycle class of every algebraic subvariety of its product with $X$ extends to the product of $X$ with such a resolved total space. Indeed the relative Hilbert schemes of the products over the smooth locus have countably many components. For a very general fibre, each occurring component dominates the pencil. A curve section through the chosen Hilbert point gives a generically finite base change. Take the closure of its relative universal cycle after completing the base curve and resolving the total space. Restriction at the chosen fibre gives the original class, by flatness there. This argument also works after replacing the chosen point by another point in the same connected Hilbert fibre component and transporting classes. The nearby cycle classes are sections of the integral cohomology local system and hence are locally constant.

Suppose the middle Künneth component $v$ of such a class is nonzero. Since $H^1(C)$ is free and $H^{2p-1}(X)$ is finitely generated, for some $m$ its reduction remains nonzero in $H^1(C,\Z/m)\otimes H^{2p-1}(X,\Z/m)$. Here the universal coefficient sequence injects $H^{2p-1}(X)/m$ into the second factor. Set $n=\dim X$ and $R=\Z/m$. Poincaré duality over $R$ makes the pairing
\[
 H^{2p-1}(X,R)\times H^{2n-2p+1}(X,R)\longrightarrow R
\]
separating. Indeed $\operatorname{Hom}_R(-,R)$ on finite modules
identifies with Pontryagin duality via $1\mapsto1/m$ in $\Q/\Z$,
so the cellular cochain pairing with homology is perfect. Take $b$ in the second group that detects a nonzero coefficient of $v$ relative to a basis of $H^1(C)$. Let $\Gamma$ be the extension of the integral class. Reduction, cup product with the pullback of $b$, and integration along $X$ give a class on the resolved total space in degree one. Its fibre restriction is precisely the nonzero contraction of $v\bmod m$ with $b$. The other two Künneth components vanish upon integration by their degrees on $X$. This contradicts Shen's theorem.

This produces at least one genus-$g$ curve with the asserted property for the fixed $X$ and all $p$. To pass to the full moduli space choose a level cover admitting a universal curve (with an origin in genus one). Work on a connected component surjecting onto moduli. Every relative Hilbert scheme of the product with $X$ for a fixed Hilbert polynomial is projective over this parameter space. An irreducible component with dominant image thus meets every fibre, including a curve just constructed. The middle component of the universal cycle class is flat for the pulled-back local system on that Hilbert component. A nonzero value cannot specialize to zero: in a local topological trivialization it is constant along paths, including at a flat limiting fibre by the specialization of cycle classes. Hence the components carrying a nonzero mixed class have proper closed image. Removing their countable union gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prod}]
The integral Künneth formula has no Tor terms because $H^*(C)$ is free. The two outside components of an algebraic class are themselves algebraic: restriction to $\{o\}\times X$ gives the first and proper pushforward to $X$ gives the coefficient of $[o]$ in the second. Their exterior products occur as algebraic classes. Lemma~\ref{van} now gives the asserted image.

Write $V=H^1(C,\Q)$ with its symplectic form. For the universal curve with level structure the connected algebraic monodromy on $V$ is $\Sp(V)$: the mapping class group maps onto $\Sp_{2g}(\Z)$ and the level subgroup has finite index \cite{farb}. On $X$ the variation is constant. In every cohomological degree of $X\times C^r$, the connected algebraic monodromy fixes the rational Hodge classes at a very general fibre by the theorem of Deligne and André \cite{andre}. The exceptional sets for the countably many $r$ may be removed together. On a Künneth component with $a$ copies of $V$, the symplectic invariants in $V^{\otimes a}$ vanish for odd $a$, and for even $a$ are spanned by the pairwise contractions \cite{weyl}. Each contraction is, up to sign, the $H^1\otimes H^1$ part $[\Delta_C]-[o]\otimes1-1\otimes[o]$ of an algebraic diagonal. These invariant tensors all have type $(a/2,a/2)$. On choosing a rational basis among them, the coefficients from $H^*(X,\Q)$ of any Hodge class must themselves have the corresponding Hodge type. This proves the all-powers assertion; restriction along a tuple of fixed points gives the converse. For $r=1$ there are no rational mixed Hodge classes. The integral Hodge classes in the middle component are therefore precisely its torsion. Taking the quotient by the cycle image proves the formula.
\end{proof}

\section{All genera and mixed powers}
\begin{theorem}\label{genus}
For each fixed $g\ge1$ one can choose a single smooth curve $C$ of genus
$g$ for all pairs $(A,N)$ of Theorem~\ref{main}. With $Y=C\times S_{A,N}$,
\[
 h(Y)=h(C)\otimes(\mathbf1\oplus\LL^{\oplus10}\oplus\LL^2),
 \qquad Z^4(Y)\simeq A^{2g}.
\]
All other integral defects vanish. Every finite mixed product of these
threefolds satisfies the rational Hodge conjecture.
\end{theorem}
\begin{proof}
Fix one surface for each pair. There are countably many pairs up to
group isomorphism. Discard the countable union of exceptional sets in
Theorem~\ref{prod}, also using the theorem with a point. Each surface
has $H^1=0$ and $H^3=A$ by Poincaré duality. In even degrees the integral
Hodge classes are algebraic by the point class and the integral
Lefschetz $(1,1)$ theorem. Thus the only defect comes from
$H^1(C)\otimes H^3(S)$. For mixed products the surface projectors
reduce rational algebraicity to the powers of $C$. This proves the
claim and finishes Theorem~\ref{main} by taking $g=1$.
\end{proof}

\section{Unramified cohomology}
\begin{corollary}\label{unr}
For $Y=C\times S$ as above, choose compatible roots of unity to
identify twists over $\C$. All the positive-degree unramified groups
with divisible torsion coefficients are
\begin{align*}
 H^1_{\nr}(\C(Y),\Q/\Z)&\simeq(\Q/\Z)^{2g}\oplus A^\vee,\\
 H^2_{\nr}(\C(Y),\Q/\Z(1))&\simeq A\oplus(A^\vee)^{2g},\\
 H^3_{\nr}(\C(Y),\Q/\Z(2))&\simeq A^{2g},
\end{align*}
with zero in higher degrees. For fixed genus, distinct groups $A$
give stably birationally distinct threefolds.
\end{corollary}
\begin{proof}
Degree one follows from étale covers and $H_1(Y)$. In degree two purity identifies the group with $\Br(Y)$. Since $H^2(Y,\mathcal O_Y)=0$, the exponential sequence identifies the latter with the torsion in $H^3(Y,\Z)$, which has the displayed Künneth decomposition. In degree three the theorem of Colliot-Thélène--Voisin \cite[Theorem 1.1]{ctv} gives the isomorphism with $Z^4(Y)$: the zero-cycles are supported on $C\times\{s_0\}$ since $\CH_0(S)=\Z$. Higher degrees vanish by cohomological dimension. In particular the invariant factors of $A$ can be recovered from $A^{2g}$,
and unramified cohomology is stable under adjoining variables.

\end{proof}

\section{Integral defects of all mixed powers}
Choose the elliptic curve $D$ very generally relative to all finite
products of the countable list of surfaces above. This single choice
makes Theorem~\ref{prod} available for every such product and gives
$D$ no complex multiplication. Write
\[
 Y=\prod_{i=1}^m S_{A_i,N_i},\qquad
 X=D^m\times Y,\qquad M=\operatorname{lcm}_{1\le i\le m}\exp A_i .
\]
Let $C_s=\binom{2s}{s}/(s+1)$ be the Catalan numbers and define
\[
 B_m(z)=\sum_{2s+1\le m}\binom m{2s+1}C_{s+1}z^s(1+z)^{m-2s-1}
       =\sum_j b_{m,j}z^j .
\]

\begin{theorem}\label{allpowers}
The group $Z^{2p}(X)$ is finite of exponent $M$ for every
$2\le p\le3m-1$, and is zero in the other codimensions.
It has a direct summand
\begin{equation}\label{lowerdef}
 \bigoplus_{j=0}^{m-1}
 \left(H^{2p-2j-1}(Y,\Z)\right)^{\oplus 2b_{m,j}} .
\end{equation}
In particular the exponent is attained on every nontrivial mixed
product throughout this range, with the original rational motive held
fixed for each $m$.
\end{theorem}

We describe the integral splitting behind the result. All contractions
below are induced by algebraic correspondences with integer coefficients.
The integral sections in the underlying free lattices need not be
algebraic.

Liu \cite{Liu} proves integral generation by divisors on all powers
of an elliptic curve, including curves with complex multiplication.
We recall the matching argument in the non-CM case to extract
simultaneous integral maps with one free output, which we will apply
to torsion on the surface factors.
\begin{lemma}\label{integralSL}
Put $V=H^1(D,\Z)$. Every integral Hodge class on every power of $D$
is algebraic. For $s\ge0$ there are $C_{s+1}$ pair-contraction maps
from $V^{\otimes(2s+1)}$ to $V$ whose combined map is a split surjection
of abelian groups.
\end{lemma}
\begin{proof}
The Hodge group is $\mathrm{SL}_2$ for the chosen elliptic curve.
In $2k$ slots the rational invariants are spanned by products of
alternating brackets, by the symplectic invariant theorem \cite{weyl}.
Each bracket is the middle component of the diagonal. It is integral,
and the three projectors on a curve are integral by using a point.

For completeness, write $[ij]=x_i y_j-y_i x_j$ for $i<j$.
Order a perfect pairing by its smaller entries. Use the standard
pairings for which the larger entries are increasing as well. These
are the $C_k$ two-row standard tableaux, counted by the ballot
argument. The relation $[il][jk]=[ik][jl]-[ij][kl]$ for
$i<j<k<l$ straightens an adjacent inversion: the first term decreases
inversions with the smaller entries fixed and the second increases
their sorted list. Hence these products span the rational invariants.
In lexicographic order with the $x$ variables first, each has a
different monic leading monomial. The sorted smaller entries determine
the pairing. The resulting triangular unit minor proves that their
span is saturated. Together with point and unit classes this proves
integral algebraicity.

Take $k=s+1$ and pair the last slot with the output via the alternating
form. Setting its coordinates to $(0,1)$ preserves the leading terms
after deleting the common last variable $y_{2k}$. Thus the corresponding
output coordinates form a primitive independent family. The other
coordinates have the same property by interchanging $x,y$ in every
slot. These two families use disjoint monomial weights on the first
$2k-1$ slots. The combined matrix therefore contains a unimodular
minor of full row size. The maps are realized by pairwise diagonal
pullback and integration on the contracted copies, with the remaining
slot identified with $D$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.85cm,font=\small]
\foreach \x in {0,1,2}{\node[draw=deepsea,circle,inner sep=2pt] at (\x,0) {$\the\numexpr\x+1\relax$};
 \node[draw=deepsea,circle,inner sep=2pt] at (\x+4,0) {$\the\numexpr\x+1\relax$};}
\draw[lagoon,thick](0,.23) to[bend left=65] (2,.23);
\draw[lagoon,thick](4,.23) to[bend left=65] (5,.23);
\draw[->,ochre,thick] (1,-.27)--(1,-.85);
\draw[->,ochre,thick] (6,-.27)--(6,-.85);
\node at (1,-1.23){$[13]v_2$};
\node at (6,-1.23){$[12]v_3$};
\node[anchor=west,align=left] at (8,-.20)
{$V^{\otimes3}\longrightarrow V\oplus V$\\[4pt]
$B_3(z)=3(1+z)^2+2z$\\[4pt]
$\phantom{B_3(z)}=3+8z+3z^2$};
\end{tikzpicture}
\caption{With three degree-one curve slots, two independent contractions
leave a copy of $V$ each. Choosing just one degree-one slot gives the
other three families, with either point or unit in the remaining slots.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{allpowers}]
Every free cohomology lattice of a surface factor has an integral
basis of algebraic classes. The free part of the K\"unneth formula
for $Y$ is their tensor product, since the integral sequence splits
as groups and its Tor quotient is finite. Every odd group of $Y$
is torsion. The only torsion in a single surface occurs in degrees
two and three and is $A_i^\vee,A_i$ respectively. Tensor and Tor
between cyclic torsion groups have order the gcd, so all torsion
on $X$ is killed by $M$. The free Hodge classes lift algebraically
by Lemma~\ref{integralSL} and the algebraic surface bases.
Thus the entire defect is a quotient of torsion.

In $D^m$ select $2s+1$ degree-one slots, and in the remaining
slots select point or unit. With $j-s$ points these have total degree
$2j+1$. Project to the indicated K\"unneth components, integrate
the point slots and evaluate the unit slots at a point. The lemma
contracts the degree-one slots onto $C_{s+1}$ copies of $V$.
The target on $D\times Y$ is
$V\otimes H^{2p-2j-1}(Y,\Z)$. Theorem~\ref{prod} makes the
projection of every algebraic input zero. The maps therefore descend
to defects. Conversely tensor any integral lattice section of the
lemma with this odd cohomology group. All resulting elements are
torsion Hodge classes. Their images in the defect give a right inverse,
simultaneously for every choice since the K\"unneth projectors are
orthogonal. Summing the choices gives \eqref{lowerdef}.

For the exponent take a single degree-one slot and $H^3(S_i)=A_i$.
The other $m-1$ curve slots and $m-1$ surface slots have free algebraic
classes in every combined codimension from zero to $3m-3$.
Their tensor summands split integrally. Thus every $A_i$ occurs in
the displayed summand in every claimed codimension. Degrees zero,
two and top follow from the unit, Lefschetz and a point.
\end{proof}

\section{The growth of each torsion layer}
For a finite abelian group $G$ write $r_{\ell,a}(G)$ for the number
of cyclic $\ell$-primary summands of order at least $\ell^a$.
Equivalently it is the dimension of
$\ell^{a-1}G/\ell^aG$ over $\mathbb F_\ell$.
Fix the prime and $a\ge1$ and set $r_i=r_{\ell,a}(A_i)$,
$H=\prod_i(12+4r_i)$ and
$D_m=\sum_p r_{\ell,a}(Z^{2p}(X))$.

\begin{theorem}\label{growth}
For the mixed products above,
\[
 \frac{B_m(1)}2(H-12^m)\le D_m\le
 \frac{4^m}4(H-12^m).
\]
For $A_i=A$ and $b=r_{\ell,a}(A)>0$ this gives
$\lim_{m\to\infty}D_m^{1/m}=48+16b$. If $b=0$, every $D_m$ is zero.
The same growth rate holds for the largest layer count in a single
codimension, allowing that codimension to vary with $m$.
\end{theorem}
\begin{proof}
For a space with free rank polynomial $F(t)$ write
$T(t)=\sum_j r_{\ell,a}(H^j_{\rm tors})t^j$.
In cohomological K\"unneth, two cyclic factors contribute to both the
tensor and the Tor degrees precisely when both orders reach $\ell^a$.
Tor is one degree lower. Therefore $F+(1+t^{-1})T$ multiplies on
products. Here
\begin{align*}
 F_Y(t)&=(1+10t^2+t^4)^m,\\
 (1+t^{-1})T_Y(t)&=
 \prod_i\big(1+10t^2+t^4+r_i t(1+t)^2\big)-F_Y(t).
\end{align*}
The right side vanishes to order at least two at $-1$, so $T_Y(-1)=0$.
Even and odd totals each equal $(H-12^m)/4$.
Multiplication by $(1+t)^{2m}$ gives the torsion polynomial of $X$.
Its even total bounds $D_m$ above since a quotient of a finite abelian
group cannot increase a layer count. The odd total for $Y$ and
\eqref{lowerdef} give the lower bound.

Finally $B_m(1)$ is at most a constant times $4^m$ and at least
$4^m$ divided by a polynomial in $m$. For the latter take an odd
integer $2s+1$ nearest $m/2$ and use
$\binom{2l}l\ge4^l/(2l+1)$ in the Catalan formula, together with
the central binomial bound on $\binom m{2s+1}$. Taking roots gives
the limit. There are at most $3m+1$ codimensions, proving the last
assertion.
\end{proof}

\section{Growth at a prescribed codimension}
For repeated powers take $b=r_{\ell,a}(A)>0$ and put
\[
 P(t)=1+10t^2+t^4+b t(1+t)^2,\qquad R(t)=(1+t)^2P(t).
\]
The odd part of the integral cohomology of the surface product gives enough classes to recover the exponential rate in each interior direction.

\begin{theorem}\label{profile}
For every sequence of integers with $p_m/m\to\lambda\in(0,3)$,
\[
 \lim_{m\to\infty}r_{\ell,a}\!\left(Z^{2p_m}(X_{A,N}^{\,m})\right)^{1/m}
       =\min_{t>0}\frac{R(t)}{t^{2\lambda}} .
\]
The maximum of this rate is $48+16b$, attained only at $\lambda=3/2$.
\end{theorem}
\begin{proof}
Write $U=1+10t^2+t^4$. The torsion polynomial of the product of the $m$ surfaces is
\[
 T_Y(t)=b t^2(1+t)\sum_{i=0}^{m-1}P(t)^{m-1-i}U(t)^i .
\]
In particular it is bounded coefficientwise below by $bt^3P(t)^{m-1}$. For any $t>0$ the torsion upper bound for the defect is at most $t^{-2p_m}(1+t)^{2m}T_Y(t)\le t^{-2p_m} R(t)^m$. This gives the upper bound.

Write $[A]_{\rm odd}$ for the terms of odd degree of a polynomial $A$. By \eqref{lowerdef} a lower bound is the coefficient of $t^{2p_m}$ in
\[
             2tB_m(t^2)[T_Y(t)]_{\rm odd}.
\]
Coefficientwise, $2tB_m(t^2)$ dominates $[(1+t)^{2m}]_{\rm odd}$ divided by $(2m+3)(m+2)$. Indeed expand $(1+2t+t^2)^m$ by the number $2s+1$ of chosen linear terms. The ratio of the two multipliers is $C_{s+1}/4^s$, and the central binomial bound used above applies.

There is a unique $u>0$ with $uR'(u)/R(u)=2\lambda$. The derivative of this mean with respect to $\log u$ is the positive variance of the law with masses proportional to $[t^j]R(t)\,u^j$, and the mean runs from zero to six. Choose an odd $k_m$ within one of $2mu/(1+u)$. Then $l_m=2p_m-3-k_m$ is even and $l_m/(m-1)\to uP'(u)/P(u)$. The lower coefficient therefore includes, up to the indicated polynomial divisor,
\[
 b\binom{2m}{k_m}[t^{l_m}]P(t)^{m-1}.
\]

For a polynomial $A$ with strictly positive coefficients in all degrees from zero to its degree, and integers $j_s$ with $j_s/s\to uA'(u)/A(u)$, the coefficient $[t^{j_s}]A(t)^s$ equals $A(u)^s u^{-j_s}\exp(o(s))$. Indeed tilt the coefficients by $u$ as above. The probability of sum $j_s$ is at most one. Round the expected occupation counts in degrees two and above, then determine the counts of zeros and ones by the two total constraints. Their proportions tend to the positive tilted probabilities. Stirling's formula gives probability $\exp(o(s))$ for this single choice. Applying the estimate to $1+t$ and $P$ gives the matching lower bound at $u$. Monotonicity of the tilted mean makes $u$ the unique minimizer. Finally $R$ is palindromic of degree six, so $u=1$ occurs precisely at $\lambda=3/2$. At every other ratio the minimum is strictly below $R(1)$.
\end{proof}

\section{A question about the defect}
For a fixed elliptic curve $D$ as in Theorem~\ref{main}, which finite abelian groups, including which nonzero cyclic groups, occur as the entire $Z^4$ of a smooth projective threefold with rational Chow motive $h(D\times J)$? The two copies in the elliptic construction arise
from a single free rank-two tensor factor.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}